\documentclass[11pt,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{etoolbox}
\makeatletter
\patchcmd{\@maketitle}{\global\topskip42\p@}{\global\topskip22\p@}{}{}
\makeatother
\usepackage{lmodern,amssymb,mathtools,booktabs,tabularx,array,enumitem,needspace,microtype,tikz,xurl}
\usepackage[textwidth=157mm,textheight=239mm,centering]{geometry}
\usetikzlibrary{arrows.meta,calc,positioning,backgrounds}
\definecolor{ink}{HTML}{173B59}
\definecolor{sea}{HTML}{00726B}
\definecolor{rust}{HTML}{A13B1D}
\definecolor{mist}{HTML}{E8F3F4}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=sea,urlcolor=ink,linktoc=all,bookmarksnumbered=true]{hyperref}
\microtypesetup{expansion=false}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{question}[theorem]{Question}
\theoremstyle{remark}

\newcommand{\result}[2]{\hyperref[#1]{#2~\ref*{#1}}}
\newcommand{\resultproof}[1]{\hyperref[#1]{\textit{proof}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\panel}[1]{{\sffamily\bfseries\color{ink}#1}}
\newcommand{\figcap}[2]{\par\smallskip\refstepcounter{figure}\label{#1}\noindent\small\textsc{Figure \thefigure.} #2\par}

\title[Half-log-concavity and stability]{Half-log-concave homogenizations of quadratics with arbitrarily many positive eigenvalues}
\author{Eren Ercan}
\email{eren321@gmail.com}
\date{}
\hypersetup{pdfauthor={Eren Ercan},pdftitle={Half-log-concave homogenizations of quadratics with arbitrarily many positive eigenvalues},pdfsubject={Half-log-concavity and stability},pdfkeywords={Half-log-concavity and stability}}
\begin{document}
\begin{abstract}
We disprove the converse in Chin's Conjecture 6.3.15. A squarefree quadratic on eight variables has a half-log-concave multiaffine homogenization and a zero with all real parts equal to one. Its coefficients are $7$ within each of two blocks and $5$ across them. With $q$ blocks the Hessian has $q$ positive eigenvalues. Adding any nonnegative constant preserves the sharp exponent $1/2$. Three products on each four-set give a sufficient criterion and determine the sharp marginal entropy region for this family.
\end{abstract}
\maketitle
\begingroup\small
\tableofcontents
\par\removelastskip
\endgroup
\smallskip
\begin{center}
\textsc{Table of results}\par\smallskip
\begingroup\small\renewcommand{\arraystretch}{1.16}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.264\linewidth}>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}p{.205\linewidth}@{}}
\toprule
\panel{Hypotheses}&\panel{Conclusion}&\panel{Result / proof}\\
\midrule
$q\ge2$ blocks of four & Sharp exponent $1/2$, positive index $q$ and a right-half-plane zero & \result{thm:chin}{Thm.}, \resultproof{sec:spectrum}\\
Four-point triangles & Variance control in every positive field & \result{thm:triangle}{Thm.}, \resultproof{pr:triangle}\\
Positive pair weights with triangles & The entropy region is $w\ge0$, $w_i+w_j\le1$ for $i\ne j$, $n\ge3$ & \result{cor:ent}{Cor.}\\
\bottomrule
\end{tabularx}
\endgroup
\end{center}
\medskip
\noindent\begin{minipage}{\linewidth}\centering

\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\node at (1.9,3.55) {\panel{Eight variables}};
\node at (7.40,3.55) {\panel{Three pairings}};
\node at (12,3.55) {\panel{One complex zero}};
\foreach \i in {1,...,4}{
 \coordinate (A\i) at (0.66,{.68*\i});
 \coordinate (B\i) at (3.14,{.68*\i});
}
\foreach \i in {1,...,4}\foreach \j in {1,...,4}
 \draw[ink!28] (A\i)--(B\j);
\foreach \i in {1,...,3}{
 \pgfmathtruncatemacro{\first}{\i+1}
 \foreach \j in {\first,...,4}{
 \draw[sea,thick] (A\i) to[bend left={17*(\j-\i)}] (A\j);
 \draw[rust,thick] (B\i) to[bend right={17*(\j-\i)}] (B\j);
 }}
\foreach \i in {1,...,4}{\fill[sea] (A\i) circle (3pt);\fill[rust] (B\i) circle (3pt);}
\node[fill=white,inner sep=1pt] at (1.9,1.7) {$5$};
\node[sea,left] at (-.04,1.7) {$7$};
\node[rust,right] at (3.84,1.7) {$7$};
\node[sea] at (0.66,.14) {$u$};\node[rust] at (3.14,.14) {$v$};
\foreach \i/\m in {0/49,1/25,2/25}{
 \begin{scope}[shift={({5.55+1.45*\i},1.9)}]
 \ifnum\i=0 \draw[sea,very thick] (0,0)--(0,.8);\draw[rust,very thick] (.8,0)--(.8,.8);\fi
 \ifnum\i=1 \draw[ink,very thick] (0,0)--(.8,0) (0,.8)--(.8,.8);\fi
 \ifnum\i=2 \draw[ink,very thick] (0,0)--(.8,.8) (0,.8)--(.8,0);\fi
 \foreach \y in {0,.8}{\fill[sea] (0,\y) circle (2.8pt);\fill[rust] (.8,\y) circle (2.8pt);}
 \node at (.4,-.43) {$\m$};
 \end{scope}}
\node[fill=mist,rounded corners=2pt,inner sep=5pt] at (7.4,.58) {$49<25+25$};
\draw[->,ink] (10.4,1.7)--(13.65,1.7) node[right] {$\Re$};
\draw[->,ink] (10.83,.4)--(10.83,3.03) node[left] {$\Im$};
\draw[dashed,ink] (12,.7)--(12,2.7);
\fill[sea] (12,2.7) circle(3pt) node[right] {$1+\mathrm i\sqrt{41}$};
\fill[rust] (12,.7) circle(3pt) node[right] {$1-\mathrm i\sqrt{41}$};
\node[below left] at (12,1.7) {$1$};
\end{tikzpicture}
\figcap{fig:two}{Each edge gives the coefficient of a monomial. On a two-by-two selection the three products satisfy the triangle inequalities. Yet on the two block values the polynomial is $42(u^2+v^2)+80uv$, which vanishes at the indicated conjugate pair.}
\end{minipage}\par\clearpage

\section{A zero in the right half-plane}
For a multiaffine polynomial $f$ in $n$ variables, write
\[
 f^{\rm hom}(x,y)=\Bigl(\prod_i y_i\Bigr) f(x_1/y_1,\ldots,x_n/y_n).
\]
Following Chin~\cite[Definitions 6.1.1 and 6.1.3]{Chin}, a polynomial $P$ with nonnegative coefficients is $\alpha$-log-concave if $\log P(z_1^\alpha,\ldots,z_d^\alpha)$ is concave on the positive orthant. Hurwitz stability means nonvanishing when all variables have positive real part.

Chin~\cite[Conjecture 6.3.15, p.~198]{Chin} proposed that for an even polynomial of degree two, $f=c+f_0$ with $c\ge0$ and $f_0$ homogeneous quadratic, half-log-concavity of $f^{\rm hom}$ is equivalent to Hurwitz stability of $f_0$. Chin derives the stable direction from the theorem of Alimohammadi, Anari, Shiragur and Vuong~\cite[Lemma 71]{AASV}, restated as \cite[Theorem 6.1.14]{Chin}. The converse fails even on the full set of squarefree quadratic monomials.

Partition $[4q]$ into $q$ blocks $B_r$ of size four. Put $X_r=\sum_{i\in B_r}x_i$ and
\begin{equation}\label{eq:blocks}
 f_q=7\sum_{r=1}^q e_2(x_{B_r})+5\sum_{r<s}X_rX_s,
 \qquad e_2(x_B)=\sum_{i<j\in B}x_ix_j .
\end{equation}
\begin{theorem}[Sharp half-log-concavity with unbounded positive index]\label{thm:chin}
For every $q\ge2$ and $c\ge0$, the largest fractional log-concavity exponent of $(c+f_q)^{\rm hom}$ is $1/2$. The Hessian of $f_q$ has $q$ positive eigenvalues. Both $f_q$ and $c+f_q$ have zeros in the open right half-plane in every coordinate.
\end{theorem}

For $q=2$, substituting $u=1+\mathrm it$ and $v=1-\mathrm it$ on the two blocks in Figure~\ref{fig:two} gives $164-4t^2$. Thus $t=\sqrt{41}$ disproves the proposed implication as soon as half-log-concavity is proved. The choice of weights comes from the interval $4/3<7/5<\sqrt2$. The lower endpoint marks the change of sign of the block contrast eigenvalue. The upper endpoint comes from the triangle inequality.

\section{Three products on four indices}\label{sec:pairs}
Let $f=c+\sum_{i<j}a_{ij}x_ix_j$ have nonnegative coefficients and be nonzero. Write $a_S$ for its coefficients, including $a_\varnothing=c$. For each field $\lambda>0$ draw a binary vector $X$ with law
\[
 \mu(S)=a_S\lambda^S/f(\lambda),\quad \lambda^S=\prod_{i\in S}\lambda_i .
\]
Write $p_i=\Pr(X_i=1)$ and $\mu_i$ for the law of $X_i$. For weights $w_i\ge0$ consider
\begin{equation}\label{eq:variance}
 \operatorname{Var}\Bigl(\sum_i w_i u_iX_i\Bigr)
 \ \le\ \sum_i w_i p_i(1-p_i)u_i^2\qquad(u\in\mathbb R^n).
\end{equation}
At $w_i=\alpha>0$ this says $\alpha\operatorname{Cov}(X)\preceq\operatorname{diag}(p_i(1-p_i))$.

\begin{theorem}[Four-point criterion]\label{thm:triangle}
Suppose that for every four distinct indices the three products
\[
 A_1=a_{ij}a_{kl},\qquad A_2=a_{ik}a_{jl},\qquad A_3=a_{il}a_{jk}
\]
satisfy all three triangle inequalities. If $w_i+w_j\le1$ for $i\ne j$, then \eqref{eq:variance} holds in every field. In particular $f^{\rm hom}$ is $1/2$-log-concave. If $n\ge3$ and all pair coefficients are positive, these inequalities describe the whole region of nonnegative weights for which \eqref{eq:variance} holds in every field.
\end{theorem}

\begin{proof}\label{pr:triangle}
Draw $X,Y$ independently with law $\mu$. We split their differences into pairs so that, given the pairs and the common coordinates, each pair can be flipped independently with either orientation equally likely. This is a pair decomposition in the sense of McQuillan~\cite[Section 3]{McQ}.

If $X=Y$ there is nothing to split. If they differ on two coordinates, use the single pair. A flip exchanges the two states, including when one is empty. For four differences the states are disjoint pairs. Remove the common factor $\lambda_i\lambda_j\lambda_k\lambda_l/f(\lambda)^2$ from each ordered probability. Each complementary split of type $s$ now has mass $A_s$ in each order. For $\{r,s,t\}=\{1,2,3\}$ assign
\begin{equation}\label{eq:split}
 b_{rs}=(A_r+A_s-A_t)/2
\end{equation}
to each ordered state of type $r$ or $s$, paired along the two edges of type $t$. Flipping one edge interchanges types $r,s$, and flipping both reverses order. All four orientations have equal mass. The masses are nonnegative and $b_{rs}+b_{rt}=A_r$, including when a product vanishes. For the middle panel of Figure~\ref{fig:two}, the products $(49,25,25)$ give $b_{12}=b_{13}=49/2$ and $b_{23}=1/2$.

Each flip traces an edge of the convex hull of the support. Fixing the other coordinates cuts out a face, and even parity leaves just the two endpoints on it.

Conditional on such an orbit the contributions from different pairs have zero cross moments. Put $d_i=X_i-Y_i$. On each pair $\{i,j\}$,
\[
 (w_i u_i d_i+w_j u_j d_j)^2
 \le(w_i+w_j)(w_i u_i^2+w_j u_j^2)
 \le w_i u_i^2+w_j u_j^2 .
\]
Sum and average, using $\Pr(d_i\ne0)=2p_i(1-p_i)$ and the independent-copy identity for variance. This proves \eqref{eq:variance}.

For necessity, choose a third index $k$ and let $\lambda_k=t^2$, $\lambda_i=1/a_{ik}$, $\lambda_j=1/a_{jk}$ and all remaining fields $t^{-3}$. As $t\to\infty$ the law becomes uniform on $\{i,k\}$ and $\{j,k\}$. Taking $u_i=1$, $u_j=-1$ and all other entries zero gives $(w_i+w_j)^2\le w_i+w_j$.
\end{proof}

\section{From variance to concavity and entropy}\label{sec:entropy}
For the lifted variables $z_{i,1},z_{i,0}$ put
\[
 P_w(z)=\sum_S a_S\prod_i z_{i,\mathbf1_{i\in S}}^{w_i}.
\]
Along a line $z_{i,b}(1+t h_{i,b})$ the second derivative of $\log P_w$ at zero equals
\[
 \operatorname{Var}_\mu\!\left(\sum_i w_i h_{i,X_i}\right)
       -\sum_i w_i\mathbb E_\mu h_{i,X_i}^2,
 \qquad \lambda_i=(z_{i,1}/z_{i,0})^{w_i}.
\]
With $u_i=h_{i,1}-h_{i,0}$ the variance is the left side of \eqref{eq:variance}. For fixed $u_i$, centering $h_{i,X_i}$ minimizes its second moment at $p_i(1-p_i)u_i^2$. Thus \eqref{eq:variance} in every field implies log-concavity. Conversely, at equal positive weights every field occurs, so the pinned limit proves sharpness.

\begin{corollary}[Marginal entropy]\label{cor:ent}
Under the triangle hypothesis and $w_i+w_j\le1$, for every field and every probability law $\nu$ supported on the support of $\mu$,
\[
 \sum_i w_i D(\nu_i\Vert\mu_i)\le D(\nu\Vert\mu),
 \quad D(\nu\Vert\mu)=\sum_S\nu(S)\log\frac{\nu(S)}{\mu(S)}.
\]
If $n\ge3$ and every $a_{ij}>0$, no further nonnegative weights work in every field.
\end{corollary}
\begin{proof}
Apply the concavity calculation to the tilted coefficients $a_S\lambda^S/f(\lambda)$. The tangent plane of the logarithm at $\mathbf1$ gives
\[
 \mathbb E_\mu\prod_i g_i(X_i)^{w_i}\le \prod_i(\mathbb E_{\mu_i}g_i)^{w_i}
\]
by first normalizing each positive $g_i$ to mean one. In the entropy inequality $D(\nu\Vert\mu)\ge\mathbb E_\nu h-\log\mathbb E_\mu e^h$, take $h=\sum_iw_i\log g_i(X_i)$ and optimize each $g_i$ independently. The inequality and equality in the supremum follow by Jensen's inequality and approximation of the likelihood ratio. In the two-point limit above, use the point mass on $\{i,k\}$ to obtain $(w_i+w_j)\log2\le\log2$.
\end{proof}

For $c=0$ one can see half-log-concavity directly. In the Rayleigh difference $\partial_i f\,\partial_j f-f\,\partial_{ij}f$, the coefficients of $x_k^2$ and $x_kx_l$ away from $i,j$ are $a_{ik}a_{jk}$ and $a_{ik}a_{jl}+a_{il}a_{jk}-a_{ij}a_{kl}$. All are nonnegative. Hence off-diagonal covariances are nonpositive, and the constant sum of the coordinates makes the covariance a graph Laplacian. Bounding each edge by $(u_i-u_j)^2\le2(u_i^2+u_j^2)$ gives the claim. A constant term changes the sum, which is why the pair argument is useful.

\section{The block spectrum}\label{sec:spectrum}
\begin{proof}[Proof of Theorem~\ref{thm:chin}]
The five occupancy patterns $4$, $3+1$, $2+2$, $2+1+1$, $1+1+1+1$ give, up to permutation,
\[
 (49,49,49),\quad (35,35,35),\quad (49,25,25),\quad (35,25,25),\quad (25,25,25).
\]
All satisfy strict triangle inequalities. Theorem~\ref{thm:triangle} and the second derivative test prove sharpness for every $c$. Writing $J_d$ for the all-ones matrix gives
\[
 H=\nabla^2 f_q=-7I_{4q}+2\operatorname{diag}(J_4,\ldots,J_4)+5J_{4q}.
\]
Its eigenvalues are $-7$ on the $3q$ within-block contrasts, $1$ on the $q-1$ block contrasts and $20q+1$ on the constant vector. For $v=\mathbf1_{B_1}-\mathbf1_{B_2}$ we have $Hv=v$ and $\mathbf1^THv=0$. Thus
\[
 c+f_q(\mathbf1+\mathrm itv)=c+2q(20q+1)-4t^2 .
\]
Take $t=\sqrt{(c+2q(20q+1))/4}$. Every coordinate has real part one.
\end{proof}

More generally, replacing $7,5$ by $s,1$ preserves the triangles for $1\le s\le\sqrt2$. The three eigenvalues become $-s,3s-4,3s+4(q-1)$. Hence the separation holds for $4/3<s\le\sqrt2$. At $7/5$ the strict inequalities and nonsingular Hessian persist on an open set of all pair coefficients. For each such Hessian the positive subspace contains a nonzero vector $v$ orthogonal to $H\mathbf1$, giving a right-half-plane zero by the same calculation.

\section{What happens for unit coefficients?}
The obstruction uses unequal pair weights. The underlying family of pairs is uniform, so it does not decide Chin's separate Conjecture~6.1.4~\cite{Chin}.
\begin{question}
If $\mathcal B$ is a nonempty family of sets of the same parity satisfying symmetric exchange, is $\sum_{B\in\mathcal B}x^B y^{[n]\setminus B}$ always $1/2$-log-concave?
\end{question}
Here symmetric exchange means that for $A,B\in\mathcal B$ and $i\in A\triangle B$ some $j\in(A\triangle B)\setminus\{i\}$ satisfies $A\triangle\{i,j\}\in\mathcal B$. In higher degree the pair argument would need compatible nonnegative masses on whole orbits of exchanges.

\end{document}